\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{Four colours suffice for strong majority edge-colouring}
\author{Daniel Cahill}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove that every finite simple graph with no leaf adjacent to a vertex of degree two admits a strong majority edge-colouring with four colours. The bound is sharp even for a triangle with one pendant edge. A parity reduction restricts the neighbourhoods of quartic vertices. We then collapse short paths and use two-colour exchanges to isolate the obstructions to proper colouring. One repeated colour suffices on each simple critical component. The remaining parallel pairs admit a local restoration coordinated on a matching. The accompanying Lean 4 development proves the theorem for edge lists and for symmetric adjacency matrices.
\end{abstract}

\section{Statement and strategy}
For an edge $e$ in a finite simple undirected graph $G$, let $N(e)$ be the set of other edges meeting $e$. A colouring is \emph{strong majority} if every colour occurs on at most half the edges in $N(e)$, for every $e$. An isolated edge imposes no restriction. An edge between degrees one and two has exactly one neighbour and makes the condition impossible. Following \cite{K}, call a graph without such an edge \emph{admissible}.

\begin{theorem}\label{main}
Every admissible graph admits a colouring $c:E(G)\to\{0,1,2,3\}$ such that
\[
  2|\{f\in N(e): c(f)=i\}|\le |N(e)| \qquad(e\in E(G),\ i\in\{0,1,2,3\}).
\]
\end{theorem}
This is Conjecture 14 of Kalinowski et al.~\cite{K}. They proved an eight-colour bound. Antoniuk, Prorok and Salia \cite{A} gave a five-colour bound and a four-colour result without degrees two and four. See also the computational investigations in \cite{D}. We use the local structure of short paths as in \cite{A} and the critical-subgraph strategy of Cranston and Rabern \cite{CR}. The argument below proves the exchange facts it needs directly.

For sharpness take a triangle $xyz$ with a leaf attached at $x$. The pendant edge forces $xy,xz$ to differ. The three neighbours of $xy$ must have distinct colours, as must the three neighbours of $xz$. Together these constraints force all four edges to differ.

\section{Degree reduction}
Call a vertex of degree three cubic and one of degree four quartic. A star is proper if all its incidences have distinct colours.

\paragraph{Splitting.}
It suffices to prove the theorem for maximum degree four with the additional property that the three colours incident at every cubic vertex are distinct. Indeed, as in the splitting argument of \cite[Theorem 12]{K}, partition the incidences at each vertex of degree $d\ge5$ into blocks of size three and two. Use one triple for odd $d$ and two for even $d$, then pairs. Replace each block by a vertex and pad each pair with a fresh pendant edge. The resulting graph is simple and admissible. Erase the padding after colouring and merge the blocks. At an end split into $q$ blocks the number of neighbours of a given colour increases by at most $q-1$, by properness in all other blocks. The degree increases from three to $d\ge 2q+1$. The two endpoint estimates add, since the original graph is simple and $|N(uv)|=d(u)+d(v)-2$.

\paragraph{Parity.}
For maximum degree at most four, we seek a strong majority colouring proper at all cubic vertices. Induct on the number of quartic vertices, applying the following reductions whenever possible.

Suppose a quartic vertex $x$ has three neighbours of even degree. Keep the corresponding three edges at $x$, move its fourth edge $e=xy$ to a fresh vertex $z$ in place of $x$, and attach two new leaves at $z$. This reduces the number of quartic vertices, preserves admissibility and simplicity, and makes both $x$ and $z$ cubic. Use a colouring of this smaller instance proper at all cubic vertices. Restore $e$ with its colour unchanged and erase the two new leaf edges.

On each of the three retained edges the number of neighbours before restoration is $3+d(v)-2$, an odd integer since the opposite degree $d(v)$ is even. Adding a neighbour raises the permitted count by one. On $e$ itself, the two distinct colours at the deleted leaves are replaced by three distinct colours. For even $d(y)$ the same parity argument suffices. For $d(y)=1$ the three neighbours have distinct colours. For $d(y)=3$ the other two edges there have distinct colours, so the five neighbours have multiplicities at most two. This exhausts the possibilities. The other edges retain their neighbourhood colour counts and every original cubic vertex remains proper.

If the first reduction is unavailable, each quartic vertex has at least two odd-degree neighbours. If a quartic vertex has a leaf, remove that edge, leaving its leaf isolated. The remaining endpoint becomes cubic, and all other quartic vertices keep their odd-degree neighbours. Restore the removed edge using the missing colour at its now proper cubic endpoint. The pendant test follows from distinctness. The three retained edges satisfy the even-degree argument above whenever their opposite endpoint has even degree. For opposite degrees one and three the same direct tests apply because the restored endpoint is proper. This operation again reduces the quartic count. Thus we may assume that every quartic vertex has at least two distinct cubic neighbours and no leaf neighbour.

\section{Boundary colours}
A branch vertex has degree three or four. A thread here consists of a path between branch vertices with all internal vertices of degree two. We allow its ends to coincide, in which case it is a cycle meeting just one branch vertex. A terminal is an edge at a branch end. We need name only threads of lengths one, two and three. Direct edges join branch vertices with no internal vertex. A two-edge return is impossible by simplicity.

Form a multigraph $F$ of three-edge threads with distinct cubic endpoints. Call a cubic vertex \emph{late} if it has degree three in $F$. All its incidences are then terminals of these threads. Delete the late vertices from $F$ and orient the remaining edges with indegree at most one. This is possible by orienting paths and cycles consistently, including a cycle of two parallel edges. A head selects its incident terminal for a colour change.

\subsection{The incidence system}
Keep the cubic and quartic vertices other than late vertices. A direct edge has the same label at both ends. All other labels occur at one vertex each. Pair two such labels for a two-edge thread (a mark), an oriented edge of $F$ (a temporary pair), or a three-edge thread with at least one quartic end (a separation requirement). All four colours are available. The prescribed head of each temporary pair will switch to its missing colour. At most one label is selected per cubic vertex.

An incidence at $v$ means an edge label at $v$. Counts \emph{off} a label omit that label from its star. For an initial assignment call an incidence protected against colour $i$ if either its vertex has no selected label and $i$ is absent off that incidence, or the selected label currently has colour $i$. In both cases $i$ is absent off the incidence after switching, provided the initial cubic star is proper. We seek the following conditions, called \texttt{Seed} in Lean. Each otherwise unpaired label is a single incidence, including a pendant edge at a cubic vertex. Edges not touching a retained branch have no label here.
\begin{enumerate}
\item Cubic stars are proper and each quartic multiplicity is at most two.
\item If colour $i$ occurs twice off a direct edge at one end, at the other end either the vertex is quartic with at most one $i$ off the edge, or the incidence is protected against $i$.
\item At either end of a mark, the opposite colour agrees with the local colour, occurs at most once off the incidence at a quartic vertex, or is a colour against which this incidence is protected.
\item Temporary pairs have equal colours and separation pairs have distinct colours.
\end{enumerate}
These pairings are unambiguous. Starting at a terminal fixes the continuation at every degree-two vertex. A terminal of a two-edge thread therefore cannot also belong to a three-edge thread. In a three-edge return the two labels differ by simplicity. Each label on a temporary pair belongs to just one branch star.

Collapse each temporary pair and each mark with at least one cubic end to one edge. Leave a mark between quartic vertices as two separate single incidences. For a separation pair at distinct vertices, attach both labels to one new vertex of degree two. A separation pair at a single quartic vertex stays as two single incidences. The resulting incidence graph allows edges with only one endpoint. A proper colouring gives a seed, including for a separation at a single vertex. Each quartic vertex retains two direct edges to distinct cubic vertices.

\subsection{Why the boundary conditions suffice}
Given a seed, change each selected label to the colour initially missing at its vertex. These changes can be made simultaneously. On ordinary marks and direct edges the labels themselves do not change. At a cubic vertex the new star is proper. At a quartic vertex nothing changes.

For a direct edge, the permitted multiplicity in its neighbourhood is two for degrees $(3,3)$ and $(3,4)$, and three for $(4,4)$. Properness and condition 2 give these bounds. At a terminal of a two-edge thread the neighbourhood consists of the other incidences at its branch end and the opposite terminal. Condition 3 bounds the multiplicity by one at a cubic end and two at a quartic end. At a pendant edge the other two incidences of its cubic vertex differ.

At a cubic end of a three-edge thread let $t$ be its terminal colour and $m$ its missing colour. The terminal test allows exactly $\{t,m\}$ on the middle edge. At the two cubic ends with data $(t,m),(u,n)$, we therefore require
\[
 t\ne u,\qquad \{t,m\}\cap\{u,n\}\ne\varnothing.
\]
The inequality tests the middle edge itself. On an oriented thread the original common colour is now missing at the head and unchanged at the tail. A cubic return has distinct terminal colours and a common missing colour.

\paragraph{Restoring the late vertices.}
At a late vertex assign three distinct terminal colours $x_1,x_2,x_3$ and call the omitted colour $y$. Each already filled opposite end specifies data $(t_i,m_i)$ with $t_i\ne m_i$. For a still unfilled end use any distinct pair for now. It suffices that
\[
 x_i\ne t_i,\qquad y\in\{t_i,m_i\}\ \text{or}\ x_i=m_i.
\]
If two $t_i$ agree, take their value for $y$. Give the remaining position its $m_i$ if that differs from $y$, and otherwise any colour outside $\{t_i,y\}$. The first two positions are unrestricted among the remaining colours. If the $t_i$ are distinct but two $m_i$ agree, take their repeated value for $y$. Fill the third position by the same rule. The other two positions forbid distinct single colours, so the two remaining colours can be assigned. If all $t_i$ and all $m_i$ are distinct within their respective triples, put $x_i=m_i$. Thus one can fill the late vertices successively. Every previously settled opposite star is unchanged. This works also when several threads lead to the same vertex.

\paragraph{Interior edges.}
Give the edges joining two degree-two vertices arbitrary initial colours. For such an edge $xy$, write $xv$ for the other edge at $x$. Admissibility implies $2\le d(v)\le4$. Let $n_i$ count colour $i$ at $v$ off $xv$. Charge $i$ a cost of $n_i$ if $v$ is quartic and $2n_i$ otherwise. A cost strictly below two allows $i$ on $xy$ for the test on $xv$. Indeed all other counts already obey the bound $\lfloor d(v)/2\rfloor$ by the star bounds or by $d(v)=2$. The total cost on this side is respectively two, four or three for $d(v)=2,3,4$. Apply the same rule at $y$. Unless both opposite vertices are cubic the total is below eight, so some colour costs less than two on both sides. For two cubic ends the intersection rule just proved gives such a colour.

Process each interior edge once, choosing a colour this way. The only tests affected are those of its two neighbouring edges and both pass after the change. The tested edge's own colour does not enter its test. A test with no interior neighbour either was handled above, is vacuous for an isolated edge, or is the middle test on a three-edge thread, settled by distinctness of its terminals. This also handles components that are cycles. It remains to construct a seed.

\section{Simple critical components}
In the collapsed incidence graph, degree counts all incidences, including single ones. An edge subgraph retains all endpoints of every edge it keeps. Call an edge subgraph critical if it is minimal under edge deletion among those without a proper four-edge-colouring. Ignore vertices of degree zero in it. A critical graph has no edge with just one endpoint, since after its deletion that vertex has a free colour. In any proper colouring a colour is free at a vertex when absent there. A component using two colours is an alternating path, cycle or isolated vertex, and thus has at most two vertices of degree one. Exchanging these colours on one component preserves properness.

\begin{lemma}
Let $H$ be an edge-minimal simple graph without a proper four-edge-colouring, of maximum degree at most four, with no isolated vertices. Suppose each quartic vertex has at most two quartic neighbours. Then every vertex has degree at least three and at least two quartic neighbours.
\end{lemma}
\begin{proof}
Delete $xy$ and colour the rest properly. Write $A,B$ for the free sets at $x,y$. They are nonempty and disjoint. For each $a\in A,b\in B$, the alternating component from $x$ must reach $y$, since otherwise a swap makes $b$ free at both ends.

Fix $a\in A$. For each $b\in B$ write $xz_b$ for the edge of colour $b$. Its other endpoint is distinct from $y$ by simplicity. No colour in $A$ is free at $z_b$, since otherwise we can recolour $xz_b$ and use $b$ on $xy$. No $t\in B$ is free at $z_b$ either. Otherwise $t\ne b$, and the $a,t$ component of $z_b$ avoids $x,y$ since they are already paired endpoints. Exchanging there frees $a$ at $z_b$ and permits the same extension.

Moreover two distinct such neighbours cannot both miss a colour $m$. It lies outside $A\cup B$. Each of their $a,m$ components must reach $x$, since otherwise exchanging frees $a$ at that neighbour and leaves the required colour $b$ free at $y$. This would give three distinct endpoints in one component. Thus among the $|B|$ neighbours at least
\[
 |B|-(4-|A|-|B|)=|A|+2|B|-4
\]
are quartic. If $y$ has degree at most two, $|B|\ge3$ forces at least three quartic neighbours at $x$, so $x$ itself is quartic since $y$ is an additional neighbour. This contradicts the hypothesis. If $x,y$ are both cubic, the bound gives two quartic neighbours of $x$.

It remains to consider a quartic $x$ with a cubic neighbour $y$. Write $A=\{a\}$, $B=\{b,c\}$. If both $z_b,z_c$ are quartic we are done. Otherwise we may suppose $z_b$ misses the fourth colour $d$. Then $z_c$ is quartic by the preceding count. Write $xw$ for the edge of colour $d$. If $w$ misses $a$, recolour $xw,xz_b,xy$ in that order with $a,d,b$. If $w$ misses $t\in B$, exchange $a,t$ on its component. This component avoids $x,y$ by the endpoint argument, and $z_b$ still misses $d$. The same three recolourings now work. Since $w$ sees $d$, it must be quartic. We have found two distinct quartic neighbours. A vertex with only quartic neighbours needs no argument.
\end{proof}

Consider a simple critical subgraph $H$ of the collapsed graph. A quartic vertex has two direct cubic neighbours, so the lemma applies. A cubic vertex of $H$ cannot have been quartic in the ambient graph. Indeed it has a quartic neighbour in $H$ whose two other quartic neighbours already exhaust that neighbour's allowance. Thus every incidence of a vertex in $H$ is in $H$. There are no artificial degree-two vertices in $H$. At each quartic vertex, two edges go to quartic neighbours and the remaining two are the original direct cubic edges. All four are direct since we never collapse a mark between quartic vertices. Consequently no mark or separation requirement crosses from $H$ to its exterior. A separation at one vertex is excluded too, since its vertex would have to be quartic.

\paragraph{A single defect.}
In $H$ the temporary edges are a matching, since every cubic vertex has at least two direct quartic neighbours. There is a cubic vertex $z$ with no prescribed change. Indeed there are cubic vertices since no quartic vertex can have four quartic neighbours. If all cubic vertices are covered by temporary edges, take any tail.

Choose a quartic neighbour $x$ of $z$, and let $y$ be the other cubic neighbour of $x$. Delete $xy$ and colour the rest properly. Write $a$ for the free colour at $x$ and $B$ for the two free colours at $y$. If the colour of $xz$ lies in $B$, give $xy$ that colour. Otherwise if $z$ misses a member of $B$, give $xy$ that colour. In the remaining case $z$ misses $a$, since its missing colour cannot be the colour of $xz$. For $b\in B$ the $a,b$ component joining $x$ and $y$ avoids $z$. Swap on the component of $z$ and use $b$ on $xy$. Its colour is now missing at $z$.

The only repeated colour is at $x$ and occurs on $xy$. At $xz$ it either occurs on the edge itself or is absent at $z$, which has no selected terminal. At the two other neighbours of $x$ the quartic stars are proper. Thus condition 2 holds. Give both labels of every collapsed pair the colour of the corresponding edge. The only marks in this component have two proper cubic ends. This gives a seed on $H$. Its removal preserves the hypotheses on the remaining system. Repeat until every simple edge subgraph admits a proper four-colouring. Finiteness ensures termination.

\section{Parallel edges}
A double in the next lemma consists of a direct edge and a parallel mark. Call the quartic endpoint its centre and the cubic endpoint its mate.
\begin{lemma}
In the remaining system remove a direct quartic--cubic edge together with its parallel mark whenever its quartic endpoint has a second such pair to a different cubic vertex or has a direct quartic neighbour. The retained graph is properly four-edge-colourable.
\end{lemma}
\begin{proof}
Suppose a critical subgraph remains. It has parallel edges $P,Q$ between $x,y$. They cannot both have quartic endpoints in the ambient graph because all quartic--quartic edges are direct and simple. Take $y$ of degree at most three. Delete $P$ and colour the rest of the obstruction properly. Choose two colours free at $y$. Both must occur at $x$, on edges $R,T$ distinct from $Q$. Their opposite ends $z,w$ are different from $y$, since neither colour occurs there. Thus $x$ is quartic.

If $z\ne w$, at least one is quartic. To see this, apply the first fan argument in the proof of Lemma 2 to these two edges. It uses only that $z,w$ are distinct from each other and from $x,y$. If both miss colours, these colours lie outside the free sets at $x,y$ and must be equal, contradicting the two-colour endpoint argument. The same argument applies to two-colour components in a multigraph, since parallel edges of those colours form a cycle of length two.

The two original direct edges at $x$ to distinct cubic neighbours must occur among $P,Q,R,T$. Since $z=w$ or at least one of $z,w$ is quartic, at most one distinct cubic neighbour can be reached among $R,T$. Consequently one of $P,Q$ is direct and the other is a mark to that same cubic vertex. The second direct cubic edge occurs among $R,T$. If $z=w$, the other edge of this pair is again a mark to the same vertex. Otherwise the quartic neighbour supplies a direct quartic edge. In either case $P,Q$ should have been removed.
\end{proof}
\subsection{Restoration}
At a centre of the first type the two direct edges and their two marks exhaust the four slots. At a centre of the second type the double, a direct edge to another cubic neighbour and a direct quartic edge exhaust them. A cubic mate cannot have two distinct centres, since these would require four incidences. Nor can a removed direct edge have two parallel marks, since the four slots at its centre are already accounted for. In particular the removed pairs partition into vertex-disjoint groups consisting of a centre and its one or two mates. A retained edge may join groups. The quartic edges joining centres of the second type form a matching.

For the first type let $u,v$ be the two retained mate colours. If they differ, give the two pairs disjoint colour sets of size two with $v$ in the first and $u$ in the second. Use both colours once per pair and equal ends on each mark. If $u=v$, take the other three colours $p,q,r$ and use $p$ on both direct edges and $q,r$ on the marks with equal ends. Every direct edge then has distinct colours off it at the centre.

For the second type let $u$ be the remaining mate colour, $e$ the other direct cubic colour and $l$ the retained quartic colour. Initially $e\ne l$. First coordinate each edge between two such centres. Write $v,d,l$ for the second end's data. If $e=d$ and $u,v$ both differ from $e$, replace $l$ by the smaller of $u,v$ using the fixed palette order. Otherwise keep $l$. The rule is symmetric, preserves properness on the retained slots and changes no mate colour. There is no conflict with a second decision since the edges form a matching.

Now use $l$ for the resulting colour. When $u\in\{e,l\}$, use the other two colours on the double with equal mark ends. Otherwise write $p$ for the fourth colour, give the direct edge $p$ and the mate's mark $l$. If the mate has no selected label, give the centre's mark $e$. The only repeat at the centre is $e$, which is missing at the mate. If the mate has a selected label it must be the one currently coloured $u$. Give the centre's mark $u$ instead. Now the centre is proper and the mate's mark is protected against $u$. At the centre the opposite colour $l$ occurs once off the mark.

In either case any double occurrence off the quartic edge must be $e$, with $u$ distinct from both $e$ and $l$. The symmetric choice prevents this occurring for the same colour at both ends. The other retained direct cubic edge has no double occurrence off it. All stars outside the groups remain proper. All remaining marks with a cubic end still agree, and all marks between quartic vertices have proper ends. Separation pairs and temporary pairs are unchanged. Thus the group assignments fit together to give the required seed.

All colour assignments are consistent. A restored direct edge is written once at its unique centre and each mark terminal belongs to a single pair. At a mate the third label is retained, since it cannot participate in another removed pair. The only changes on retained edges were made on a matching before filling the groups. We have constructed a seed in every component and therefore the required colouring. This proves Theorem~\ref{main}. \hfill$\square$

\section{Formal verification}
\raggedright
The accompanying Lean 4.10.0 project uses the standard library only. Its theorem \texttt{Majority.strong\_majority\_four} has type \texttt{Majority.Conjecture14}. The quantified graph is a list of increasing vertex pairs on $\mathrm{Fin}\,n$ with multiplicities one and endpoint degree sums different from three. The open neighbourhood explicitly excludes the tested edge. The proof reduces to branch incidence systems, verifies the critical-subgraph and restoration arguments and constructs the required existential witness. There is no unproved graph-colouring hypothesis.

The corollary \texttt{Majority.Matrix.four\_for\_matrices} starts with an arbitrary symmetric Boolean adjacency matrix with zero diagonal and rules out a leaf next to a degree-two vertex. Its edge test counts the concatenation of the two lists of other neighbours' edge colours. The translation to the edge-list formulation is proved in Lean. In particular this is a second specification of the same result, using the same underlying proof. The theorems \texttt{paw\_admissible} and \texttt{paw\_sharp} verify the lower bound. The finite colour tables use kernel reduction. No numerical experiment is a premise of the theorem.

\paragraph{Disclosure.}
Daniel Cahill directed the research. OpenAI Codex (GPT) developed the mathematical argument, formalization, text and verification software. The proof was checked using Lean 4 and exact computational tests. Independent human peer review and exhaustive priority verification remain outstanding.

\end{document}